\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[a4paper,textwidth=164mm,top=23mm,bottom=23mm,headheight=15pt,headsep=6mm,footskip=13mm]{geometry}
\usepackage{enumitem,xcolor,fancyhdr,etoolbox}
\makeatletter
\patchcmd{\l@section}{1.0em}{.65em}{}{\PackageError{paper}{Check section spacing}{}}
\makeatother
\definecolor{ink}{HTML}{132F4D}
\definecolor{link}{HTML}{0E5167}
\usepackage[unicode,colorlinks,linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfglyphtounicode
\begingroup
\def\mapsizes#1#2{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\def\mapop#1#2{%
  \pdfglyphtounicode{#1display}{#2}\pdfglyphtounicode{#1text}{#2}}
\mapsizes{parenleft}{0028}
\mapsizes{parenright}{0029}
\mapsizes{bracketleft}{005B}
\mapsizes{bracketright}{005D}
\mapsizes{floorleft}{230A}
\mapsizes{floorright}{230B}
\mapsizes{ceilingleft}{2308}
\mapsizes{ceilingright}{2309}
\mapsizes{braceleft}{007B}
\mapsizes{braceright}{007D}
\mapsizes{angbracketleft}{27E8}
\mapsizes{angbracketright}{27E9}
\mapsizes{slash}{002F}
\mapsizes{radical}{221A}
\mapop{circlemultiply}{2A02}
\mapop{circleplus}{2A01}
\mapop{product}{220F}
\mapop{summation}{2211}
\mapop{integral}{222B}
\mapop{intersection}{22C2}
\mapop{union}{22C3}
\mapop{logicaland}{22C0}
\mapop{logicalor}{22C1}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{vextenddouble}{2016}
\pdfglyphtounicode{hatwide}{005E}
\pdfglyphtounicode{hatwider}{005E}
\pdfglyphtounicode{hatwidest}{005E}
\pdfglyphtounicode{tildewide}{007E}
\pdfglyphtounicode{tildewider}{007E}
\pdfglyphtounicode{tildewidest}{007E}
\pdfglyphtounicode{bracelefttp}{23A7}
\pdfglyphtounicode{braceleftmid}{23A8}
\pdfglyphtounicode{braceleftbt}{23A9}
\pdfglyphtounicode{braceex}{23AA}
\pdfglyphtounicode{bracerighttp}{23AB}
\pdfglyphtounicode{bracerightmid}{23AC}
\pdfglyphtounicode{bracerightbt}{23AD}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenleftex}{239C}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{parenrightex}{239F}
\pdfglyphtounicode{parenrightbt}{23A0}
\endgroup
\fi
\hypersetup{pdftitle={Singular mass in multiplicative orbit averages},pdfsubject={Exact spectra for the Furstenberg sequence and its higher rank analogues}}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\setlist{topsep=5pt,itemsep=3pt,parsep=0pt}
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.2em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}

\newcommand{\dd}{\,d}
\hypersetup{bookmarksdepth=2}
\newcommand{\HH}{\mathcal H}

\newcommand{\dist}{\operatorname{dist}}

\newcommand{\cI}{\mathcal I}
\newcommand{\cC}{\mathcal C}

\newcommand{\sm}{\operatorname{sing}}

\newcommand{\ubar}{\underline{\kappa}}
\newcommand{\obar}{\overline{\kappa}}
\newcommand{\nuo}{\nu_{\!O}}

\hypersetup{pdfauthor={Axel Hu (sponsor), OpenAI Codex (research, writing and formalization)},pdftitle={Singular mass in multiplicative orbit averages}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink}Singular mass in multiplicative orbit averages\par}
\medskip
{\large Exact spectra for the Furstenberg sequence and its higher rank analogues\par}
\medskip
{\normalsize Sponsored by \textbf{Axel Hu}\par}
{\small Research, writing and Lean formalization by OpenAI Codex\par}
\end{center}

\begin{abstract}
Let $q_1<q_2<\cdots$ be the products of nonnegative powers of
$d\ge2$ pairwise coprime integers greater than one. Take the supremum of
the singular mass over the weak limits of the empirical distributions
of $q_n x$ modulo one. At each level $0<a<1$ both the exact level
set and the upper level set have Hausdorff dimension $1-a^{1/d}$,
with infinite measure in that dimension on every interval. For
doubling and tripling the exponent is $1-\sqrt a$. The answer is
unchanged if one measures the mass on a prescribed finite orbit or
the upper limit of the modulus of a nonzero Weyl average.

We count prefixes in two directions. Reading digits from the right
gives an induction for thin layers of multipliers. Reading from the
left adds one to the power of the saving. This gives different sharp
spectra for thin layers, annuli and increasing radial weights.
The construction realizes entire segments of limit laws. For any
decreasing Fourier bound and any prescribed subsequence of simplex
averages, we decide when a given positive
level can carry a probability with that bound.
The criterion uses one term per occupied dyadic range of heights
and allows simultaneous attainment of the critical dimension.
\end{abstract}

\begingroup
\small
\tableofcontents
\endgroup

\section{How much of a limit law can be singular?}\label{sec:intro}

The first few terms of the Furstenberg sequence are
\[
        1,\ 2,\ 3,\ 4,\ 6,\ 8,\ 9,\ 12,\ 16,\ 18,\ 24,\ 27,\ldots
\]
For a typical $x$ their multiples of $x$ are uniformly distributed
modulo one. There are also many exceptional $x$. To measure the size
of a departure from uniform distribution, consider a weak limit of
the empirical laws. It is invariant under both doubling and tripling.
Its absolutely continuous part is a constant multiple of Lebesgue
measure. How large can the rest be, and how many starting points
produce a prescribed proportion?

Write $m$ for Haar probability on $\T=\R/\Z$ and
$e(y)=\exp(2\pi i y)$. Throughout, $b_1,\ldots,b_d$ are pairwise
coprime integers greater than one and $d\ge2$. Order the products
$b^u=\prod_i b_i^{u_i}$, $u\in\Z_{\ge0}^d$, as $q_1<q_2<\cdots$.
Let $\cC(x)$ denote the set of weak accumulation points of
\[
            \frac1N\sum_{j=1}^N\delta_{q_jx}.
\]
Write $\sm(\mu)$ for the mass of the part of $\mu$ singular to $m$,
and put
\[
 A(x)=\sup_{\mu\in\cC(x)}\sm(\mu),\qquad
 A_O(x)=\sup_{\mu\in\cC(x)}\mu(O).
\]
Here $O$ is a finite orbit on which the multiplications act as
permutations and together act transitively. For example $O=\{0\}$
is allowed. Use $\nuo$ for its uniform law. We take a supremum
because singular mass can drop under a weak limit.

\begin{theorem}\label{thm:first}
Fix $0<a<1$. For each of the following statistics $F$, the sets
$\{F=a\}$ and $\{F\ge a\}$ both have Hausdorff dimension
\begin{equation}\label{eq:first}
                         1-a^{1/d}.
\end{equation}
\begin{enumerate}
\item $A$ and $A_O$, for every prescribed $O$.
\item For each $h\in\Z\setminus\{0\}$ and nonnegative integer $D$,
\[
 \limsup_{N\to\infty}\ 
 \sup_{\deg P\le D}
 \left|\frac1N\sum_{j=1}^N e\big(hq_jx+P(u(j))\big)\right|,
 \qquad q_j=b^{u(j)} .
\]
The polynomials in the exponent vectors have real coefficients
and may change with $N$. Degree zero gives the usual Weyl sum.
\end{enumerate}
Each set has infinite Hausdorff measure in dimension \eqref{eq:first}
in every nonempty open interval. For this fixed $a$ there is a common
subset of all the exact levels, for every indicated $O,h,D$,
with these same size properties.
There one can require, for every jointly ergodic probability $\eta$,
\[
               (1-v)m+v\eta\ \in\ \cC(x)\qquad(0\le v\le a).
\]
\end{theorem}

For instance a limiting weight of one quarter on zero for the
Furstenberg sequence has an exceptional set of dimension one half,
whether or not we exclude all larger singular masses. Requiring a
specified non-Haar ergodic limit gives dimension zero. The theorem
places no restriction on the existence of a nonatomic, singular,
jointly ergodic law. No classification at zero entropy is used.

\subsection{Previous results and the averaging domain}

Fan, Queff\'elec and Queff\'elec obtained a positive dimension bound
and constructed a probability with vanishing Fourier coefficients on
the exceptional set for the Furstenberg sequence
\cite[Theorems~2.7 and 2.9]{FQQ}. Their survey
\cite[Theorem~3.5]{FQQs} records full dimension, crediting Usuki.
Usuki \cite[Theorem~1.4, Corollary~1.5 and footnote~1]{Usuki}
proved full dimension for divergence of square averages in the two
exponents and discussed the change of averaging domain.

The entropy estimate in \cite[Theorem~1.6]{Usuki} is particularly
close to our question. For a square of exponents it bounds the
dimension of points admitting a limit of low entropy, even without
multiplicative independence. In the independent case
\cite[Corollary~1.7]{Usuki} gives dimension zero for admission of
a non-Haar ergodic limit. In our setting the entropy of each
invariant probability for multiplication by $b_i$ is
$(1-\sm(\mu))\log b_i$, with the same logarithm used for entropy.
This follows from Rudolph's positive entropy theorem \cite{Rudolph}
as explained in Section~\ref{sec:entropy}. The present calculation
concerns the full range of masses in \emph{multiplier order}.
Already for two generators, a triangle of exponents and a square
can give different proportions to a single translated cone.
The companion manuscript \emph{Spatial profiles of multiplicative
orbits} gives the square spectrum and a joint position law.
It also recovers the full simplex spectrum of Theorem~\ref{thm:first}
and uses the polynomial phase argument of
Section~\ref{sec:phases} for more general windows. Our proof here
is independent and treats thin layers as well.

For Fourier decay, \cite[Theorems~3.5 and 3.6]{FQQs} gives the rate
$O(1/\log\log |k|)$ on the exceptional set and rules out
$O((\log\log |k|)^{-1-\epsilon})$. We give a series criterion for
arbitrary decreasing bounds, for each exact level, and compute its
dependence on a prescribed sequence of sampling times. A probability
concentrated on a set means that it gives the set full mass.
Where we require containment of the closed support we say so.

\subsection{Why the exponent changes with the rank}

Think of $x$ as known to $t$ binary digits. Suppose its first $s t$
digits are free and the others enforce a close approximation by
a point of denominator $b_1^k$, with $\log_2 b_1^k$ near $s t$.
All multipliers containing that factor see the approximation.
In logarithmic coordinates their region occupies a fraction
$(1-s)^d$ of the simplex. Even a very short region at the top
sees the larger proportion $(1-s)^{d-1}$.

The difficulty is the converse. A large singular mass supplies
many visits to a small collection of arcs, with no preferred
denominator and no specified list of successful sites. At one
height we condition on the low digits of a word in the last base.
At each new group of sites, one successful test restricts the fresh
digits by a permutation of a grid. A density of successes lets us
forget \emph{which} test succeeded. An induction bounds how much
information could have survived up to any one group. After a
suitable group we keep only disjoint tests. Their saving adds to the
prefix saving without charging a digit twice. The same calculation,
now reading ordinary prefixes, integrates the thin layers. The
truncated term in this calculation is what makes annuli sharp.

\section{Windows, weights and effective dimension}\label{sec:results}

Use base two logarithms for lengths and counting. Put
\[
 c_i=\log_2 b_i,\quad H(u)=\sum_i c_i u_i,\quad
 z_t(u)=(c_1u_1,\ldots,c_du_d)/t,\quad
 \Delta=\{z\ge0:|z|_1\le1\}.
\]
The height function on $\Delta$ is $r(z)=|z|_1$.
The cutoff $H<t$ gives precisely the first terms in multiplier
order. As $t$ is real and there are no ties it realizes every
positive initial length. Denote the normalized volume on $\Delta$
by $\omega$. Its radial density is $d r^{d-1}$ on $[0,1]$,
where $d$ is the rank. Write $\omega_1$ for normalized surface
measure on the face $r=1$.

A sequence of heights $\mathcal T=(t_n)$ always tends to infinity.
We use the following two types of averages.
\begin{enumerate}
\item On $H<t_n$ use weights $w(H/t_n)$ and divide by their sum.
Here $w$ is any bounded nonnegative nondecreasing function on $[0,1]$
with positive integral. This includes $w=1$ and
$w=\mathbf 1_{[\lambda,1]}$, $0\le\lambda<1$.
\item On $\ell_n\le H<t_n$ use the uniform law, where
$t_n-\ell_n\to\infty$ and $\ell_n/t_n\to1$.
We call this a thin window and use the subscript $\mathrm{thin}$.
\end{enumerate}
Changing the lower endpoint in the first type of annulus to
$\lambda t_n+o(t_n)$ does not affect its limits.
We also consider the joint empirical law of $(z_{t_n}(u),b^u x)$.
Write $\cC_w(x)$, $A_w(x)$ and $A_{O,w}(x)$ for the preceding
statistics on the circle with the indicated average. The sequence
$\mathcal T$ is suppressed.

For $0\le s\le1$ let
\begin{align}
 a_w(s)&=\frac{\int_s^1 w(r)(r-s)^{d-1}\dd r}
                    {\int_0^1 w(r) r^{d-1}\dd r},&
 a_{\mathrm{thin}}(s)&=(1-s)^{d-1}.                 \label{eq:aw}
\end{align}
Both expressions are continuous and strictly decreasing from one
to zero. For an annulus the first expression becomes
\begin{equation}\label{eq:ann}
         a_{[\lambda,1]}(s)
           =\frac{(1-s)^d-(\lambda-s)_+^d}{1-\lambda^d},
              \qquad y_+=\max(y,0).
\end{equation}

Represent $x$ by its member in $[0,1)$, with the terminating binary
expansion when available. Let $K_t(x)$ be the Kolmogorov complexity
of the first $\lfloor t\rfloor$ digits, for a fixed universal
machine. Either plain or prefix-free complexity gives the same
statements. We use only two elementary facts. A computable finite
enumeration with $M$ outputs and a description of length $L$
allows an index of $\lceil\log_2 M\rceil$ bits in addition to
$L$ and logarithmic delimiters. For real $k>0$ fewer than
$2^{\lceil k\rceil}$ strings have complexity less than $k$. Write
\[
 \ubar(x)=\liminf_{n\to\infty}K_n(x)/n,\qquad
 \obar(x)=\limsup_{n\to\infty}K_n(x)/n.
\]
In particular, $\{\ubar<s\}$ is $\HH^s$-null for $s>0$.
Indeed for each rational $0<p<s$ there are at most $2^{pn+1}$
descriptions of length below $pn$ at level $n$, giving a summable
$s$-cover.

\begin{theorem}[Pointwise bound]\label{thm:upper}
Suppose the circle laws of either type converge to $\mu$ on the
chosen sequence. Then
\begin{equation}\label{eq:point}
        \sm(\mu)\le a_w\left(\limsup_n K_{t_n}(x)/t_n\right).
\end{equation}
In the thin case use $a_{\mathrm{thin}}$. In particular every
cluster law dominates $(1-a_w(\ubar(x)))m$. For convergence at
all heights one can use $\obar(x)$. There is no computability
assumption on the weights, times or limit law.
\end{theorem}

In statements about many systems at once, a system consists of
the list of bases and a sequence of heights. One can also specify
countably many thin windows for each system. Write $\cI$ for the
simplex of jointly invariant probabilities for the current list of
bases. A probability is called Rajchman if its Fourier coefficients
tend to zero.

\begin{theorem}[Attainment]\label{thm:lower}
Fix $0<s<1$ and any countable family of systems. In every nonempty
open interval there is a compact set $X$ of infinite $\HH^s$ measure
on which $\ubar=s$ and $\obar=1$. For every $x\in X$, every system,
all its weights simultaneously and its prescribed thin windows,
\begin{align}
 \{(1-v)m+v\eta:\ &\eta\text{ jointly ergodic},\ 0\le v\le a_w(s)\}
               \ \subseteq\ \cC_w(x) \nonumber\\
               &\subseteq\ (1-a_w(s))m+a_w(s)\cI .  \label{eq:segments}
\end{align}
The set $X$ can support a Rajchman probability $\sigma$ with
$\sigma(I)=o(|I|^s)$ uniformly as the length of the interval $I$
tends to zero. It has packing dimension one.
\end{theorem}

Here and below a countable family for an exact dimension assertion
is nonempty. All sets in \eqref{eq:segments} use the same prescribed
sequence, though different subsequences can furnish different laws.
The closed convex hull of the middle set is the entire set on the
right, by ergodic decomposition. We retain the convex hull in that
statement.

\begin{corollary}\label{cor:levels}
For either kind of average, each of $A_w$ and $A_{O,w}$ has level
set and upper level set at $a_w(s)$ of dimension $s$, with locally
infinite $\HH^s$ measure. The same conclusion holds if we require
the particular limit $(1-a_w(s))m+a_w(s)\eta$ for any given
singular jointly ergodic $\eta$.
\end{corollary}
\begin{proof}
The pointwise bound on subsequences gives $\ubar\le s$ for the
upper level sets. The set $\{\ubar\le s\}$ has dimension at most
$s$ by the same description count with any $p>s$.
For the lower bounds use \eqref{eq:segments}, in particular
$\eta=\nuo$. The uniform law on the finite orbit is jointly ergodic.
\end{proof}

For any continuous real $f$, the largest limiting average on $X$
is therefore
\[
     \int f\dd m+a_w(s)\left(\max_{\eta\in\cI}\int f\dd\eta
                                        -\int f\dd m\right).
\]
Changing sign gives the smallest one. Section~\ref{sec:phases}
proves the assertion with polynomial phases, including phases
chosen anew at every cutoff.

\section{A criterion for prescribed Fourier decay}\label{sec:criterion}

We use integer frequencies on the circle,
$\widehat\sigma(k)=\int e(-kx)\dd\sigma(x)$.
Let $\Psi\colon[1,\infty)\to(0,\infty)$ be nonincreasing with
limit zero. If given on the integers, extend by rounding down.
For each occupied dyadic interval $[2^j,2^{j+1})$, $j\ge0$, let
$T_j$ be the smallest member of $\mathcal T$ in it.
Only occupied indices occur in sums involving $T_j$. The criterion is divergence of
\begin{equation}\label{eq:condensation}
                         \sum_j\Psi(2^{T_j}).
\end{equation}
One can replace $T_j$ in \eqref{eq:condensation} by $2^j$ with
the \emph{same occupied indices}, or by any fixed positive multiple
of $T_j$. Indeed, list the occupied indices in increasing order.
Going forward $p$ places on this list multiplies the height by
at least $2^{p-1}$. By monotonicity the change in the series is
bounded above and below by finite shifts along the list.

\begin{theorem}[A Fourier criterion]\label{thm:sharp}
Fix $0\le s<1$.
\begin{enumerate}
\item If \eqref{eq:condensation} converges, then for every
probability $\sigma$ with $\widehat\sigma(k)=O(\Psi(|k|))$,
almost every $x$ has joint empirical law tending to
$\omega\otimes m$ on the full simplex along $\mathcal T$.
Thus all its fixed increasing weights give the Haar limit.
\item If \eqref{eq:condensation} diverges, there is a probability
$\sigma$ with $\widehat\sigma(k)=o(\Psi(|k|))$ and
$\sigma(I)=o(|I|^s)$ for which almost every $x$ satisfies
$\ubar(x)=s$, $\obar(x)=1$ and \eqref{eq:segments}
simultaneously for all the fixed increasing weights.
The same probability works for any countable family of systems
for which the respective series diverge. In this direction we can
also include their prescribed thin windows.
\end{enumerate}
\end{theorem}

Part (i) concerns fixed weights, including all annuli of limiting
positive relative thickness. Section~\ref{sec:four} gives a
separate sufficient condition for equidistribution in all thin
windows. In part (ii) we assert concentration on the indicated
set. Preserving an arbitrary numerical bound under restriction to
compact subsets does not enter the proof.

\begin{corollary}\label{cor:gauge}
For the full simplex averages write $A,A_O$ for the statistics
restricted to $\mathcal T$. A probability
with Fourier coefficients $O(\Psi)$ can give positive mass to
$\{A\ge a\}$, $0<a\le1$, if and only if \eqref{eq:condensation}
diverges. In this range the largest $s$ for which it can also
satisfy $\sigma(I)\ll |I|^s$ is $1-a^{1/d}$. At that exponent the
probability can be concentrated on $\{A=a\}$, with both bounds
improved to little $o$. One may simultaneously prescribe this exact
value for every $A_O$ and all the Weyl statistics of
Theorem~\ref{thm:first}.
\end{corollary}
\begin{proof}
A uniform power bound implies $\ubar\ge s$ almost everywhere by
the description count. Use Theorems~\ref{thm:upper}
and~\ref{thm:sharp}, the finite orbit at zero and
Section~\ref{sec:phases}.
\end{proof}

For all initial lengths take integer heights. Moving a high cutoff
by one changes $o(1)$ of the terms. All large dyadic intervals
are occupied, and the series becomes $\sum_{j\ge1}\Psi(2^{2^j})$.
The same series occurs in the single-base problem
\cite[Theorem~1.1(i)]{Partial} of compatible normality and
nonnormality requirements with at least one negative requirement.
Here the tests prescribe singular mass for several generators.
They concern full measure, with no claim on the closed support.
The series allows $o(1/(\log\log |k|\log\log\log |k|))$ at large
frequencies. For $\Psi(k)=1/\log\log k$ the heights $2^{j^2}$
give convergence, while $2^j$ gives divergence.

\subsection{The spatial statement used in the construction}

For $v\in\Delta$ put $C(v)=\{z\in\Delta:z_i\ge v_i\ \forall i\}$.
For $p=\omega$ or $\omega_1$ define
\begin{equation}\label{eq:profile}
         \Pi(p,v,\eta)=p|_{C(v)}\otimes\eta+
                             p|_{\Delta\setminus C(v)}\otimes m .
\end{equation}
On the full simplex in part (ii) every such law with $s\le r(v)\le1$
and $\eta$ jointly ergodic occurs as a limit with $p=\omega$.
For the indicated thin windows the same holds with $p=\omega_1$.
The claims are simultaneous. On a face of height $r>0$ the relative
area cut out by $C(v)$ is $(1-r(v)/r)_+^{d-1}$. Thus reweighting the
first profile by $w(r)$ gives the coefficient $a_w(r(v))$ of
$\eta$, and the second profile gives $a_{\mathrm{thin}}(r(v))$.
The boundary of the cone relative to the ambient simplex is null for
both position laws, including the limiting cases $r(v)=0,1$.

\section{Two counts for small targets}\label{sec:count}

Let
\[
 V_d=\frac1{d!\prod_i c_i},\qquad L_d=dV_d .
\]
Cover the positive orthant with the half-open unit boxes based at
integer vectors. The height varies by at most $\sum c_i$ on each.
Consequently
\begin{align}
 \#\{H<t\}&=V_dt^d+O((1+t)^{d-1}),\nonumber\\
 \#\{t-B\le H<t\}
 &=L_dBt^{d-1}+O(t^{d-1}+B^2t^{d-2})             \label{eq:slab}
\end{align}
for $1\le B\le t$, $t\ge1$. In rank one the second count is
$B/c_1+O(1)$. For $0\le h\le t$ the upper bound
$O((1+B)(1+h)^{d-1})$ always holds for the layer ending at $h$.
Fixing any one exponent lowers the power by one for $d\ge2$.

For the full simplex the $z_t$ marginal tends to $\omega$, by
Riemann sums. For a thin window it tends to $\omega_1$.
Indeed thicken its two parallel faces by the fixed height variation
above and replace the value of a continuous test in each box by
its value at the vertex. The extra volume is negligible by
\eqref{eq:slab}, and ordinary integration on parallel sections gives
the face law. Each index set is F{\o}lner, meaning that translation by
any fixed nonnegative integer vector changes only a vanishing
fraction of its sites. The boundary at a coordinate hyperplane
is covered by the fixed-coordinate estimate. The same argument
applies after restriction to any translated orthant of positive
limiting fraction, and to its complement if that has positive
fraction. The perturbation of $z_t$ under fixed index shifts tends
to zero. Thus every joint limit is invariant under each map
$(z,y)\mapsto(z,b_i y)$.

Take integers $R\to\infty$ with $R=o(t)$ and put
$B=\lfloor\sqrt R\rfloor$. At every site $u$ a list of at most
$2^{o(R)}$ open arcs of length at most $C2^{-R}$ is fixed.
The constant and the little $o$ bound are uniform in $u$.
The lists can vary with the site. We count a site once when
$b^u x$ meets its list. A cell of height $t$ is a half-open
dyadic interval of length $2^{-\lceil t\rceil}$.

\begin{theorem}[Finite resolution]\label{thm:fine}
Uniformly for $0\le g\le1$, the set meeting either one of the
following requirements, considered separately, intersects at most
$2^{(1-g)t+o(t)}$ cells of height $t$.
\begin{enumerate}
\item In $t-B\le H<t$ there are at least
$L_d B(gt)^{d-1}$ hits.
\item In $\ell\le H<t$, $0\le\ell\le t$, there are at least
\begin{equation}\label{eq:bandcount}
                  V_d\big((gt)^d-(gt-t+\ell)_+^d\big)
\end{equation}
hits, where $(t-\ell)/t$ is bounded below by a positive constant.
\end{enumerate}
A deficit $o(Bt^{d-1})$ in (i) or $o(t^d)$ in (ii) is allowed.
The assertions are sequential, with no requirement on the rate
of $R\to\infty$.
\end{theorem}

For example, divide the layer into sections by fixing the last
coordinate. There can be many ways to score a high proportion of
hits on each section. We will only use a precise hit count on one
chosen section, along with coarse information on later sections.
We do not encode the locations of the hits individually.

\subsection{Adding a prefix saving to later tests}\label{sec:add}

Consider words with $n$ letters, each from the same alphabet of
size $b$. Set $w=\log_2 b$ and assume $nw=O(t)$.
The alphabet may grow. There are groups labelled by $1,\dots,n$.
Each word under consideration has a nonempty active set $F$ of
groups. At an active label $i$ it has a score $C_i\ge0$. Put
\[
       Y=\max_{i\in F}\{C_i+w\,\#\{j\in F:j>i\}\}.
\]
For every integer $m\ge0$,
\begin{equation}\label{eq:charge}
 (m+1)w\sum_{i\in F} C_i^m
 \le (Y+w)^{m+1}-(Y+w-w\#F)_+^{m+1}.
\end{equation}
Use $0^0=1$. Indeed, in reverse order the scores are bounded by
$Y,Y-w,\ldots,Y-w(\#F-1)$, all nonnegative. The integral of
$(m+1)x^m$ on the interval of length $w$ immediately to the right
of each such bound dominates the corresponding summand.

The two hypotheses for counting are as follows.
\begin{enumerate}
\item For fixed $i,c$, the words with $i\in F$ and $C_i\ge c$ have
at most $2^{iw-c+o(t)}$ distinct prefixes up to $i$.
We only need this uniformly for $|c|=O(t)$.
\item Fix a block length $J$ and a shift $0\le\delta\le J$.
Activity at $j$ tests the $J$ letters ending at $j+\delta$.
If the block fits, conditional on the prefix preceding the block,
at most $M$ blocks admit such activity in any continuation.
Here $J\to\infty$, $Jw=o(t)$ and $\log_2 M=o(Jw)$.
\end{enumerate}
If $Y\ge Y_0$ for all the words, with $0\le Y_0=O(t)$, their
number is at most
\begin{equation}\label{eq:total}
                         2^{nw-Y_0+o(t)}.
\end{equation}

To prove this, record a maximizing index $i$. Of the later active
labels discard those whose blocks start at or before $i$ or go
past the end. At most $2J$ labels are discarded. Keep a most
numerous residue class of the remaining endpoints modulo $J$,
and let $S$ be the set of endpoints in it. The blocks are disjoint.
All possible records $(i,S)$ fit into at most
\[
                (n+1)J\, 2^{\lfloor n/J\rfloor+1}
\]
descriptions. We can take $J\le n$ in the applications. The record
implies
\[
              C_i\ge Y_0-wJ(\#S+2).
\]
For this record the first hypothesis bounds the number of prefixes.
Beyond $i$ there are at most $b^{n-i}(M/b^J)^{\#S}$
continuations, by visiting the marked blocks in increasing order
and allowing every letter in each gap. The factors $b^{J\#S}$
cancel, leaving a loss of at most
$2Jw+\#S\log_2 M+o(t)$ bits. Since $\#S\le n/J$, this proves
\eqref{eq:total}. In particular the prefix estimate is used only
once.

We give one detail for checking the second hypothesis. In a group
with $P$ sites suppose each site permits at most $K$ new blocks
under the conditioning. Count pairs of a block and a permitted
site. If activity requires at least $A>0$ sites, there are at most
$PK/A$ blocks. Even if a different continuation witnesses each
permission, this is an upper bound. Thus an active fraction
$1/R$ can be used at a cost of just $\log_2 R$ extra bits.

\section{Reading in opposite directions}\label{sec:proofcounts}

\subsection{A layer read from the least significant digit}

We prove Theorem~\ref{thm:fine}(i) by induction. Put $b=b_d$,
$w=c_d$ and $n=\lceil t/w\rceil$. Write
\[
        x=(m_0+r)/b^n,\quad 0\le m_0<b^n,\quad 0\le r<1.
\]
Here $m_0$ is an integer. Read it from the right, including leading
zeros. Group sites by $k=n-u_d$, so $1\le k\le n$. Write
$H'(u')=\sum_{i<d}c_i u_i$. If $q=\prod_{i<d} b_i^{u_i}$, the test
in group $k$ is at
\begin{equation}\label{eq:low}
 q y_k\bmod1,\qquad
 y_k=\frac{m_0\bmod b^k+r}{b^k},\qquad
 t_k-B\le H'(u')<t_k,\qquad t_k=t-(n-k)w .
\end{equation}
In particular $q\le b^k$. Rounding $r$ down to a multiple of
$2^{-R}$ changes every observation by at most $2^{-R}$ in circle
distance. Enlarge all arcs by this amount on both sides. We now fix
the rounded offset, at a total cost of $R$ bits. Counting the possible
integers $m_0$ is enough, since a full $b$-adic cell meets a bounded
number of the dyadic cells in question.

Let $N_k$ be the number of hits in the enlarged tests. Call a nonempty
group active if $N_k$ is at least $1/R$ of the group's cardinality.
The inactive groups account for $o(Bt^{d-1})$ hits. Take
\[
                 J=\lfloor R/(2w)\rfloor,\qquad \delta=0.
\]
After the low $k-J$ digits have been fixed, the new $J$ digits move
$qy_k$ through a translated full grid of step $b^{-J}$.
Indeed the new integer ranges from $0$ through $b^J-1$ and
multiplication by $q$ permutes its residues modulo $b^J$.
Each enlarged arc therefore allows at most one block for large $R$.
The last paragraph of Section~\ref{sec:add} gives
$M\le R\,2^{o(R)}$. The same rounded offset works in every group.

For $d=2$ each group has at most $B/c_1+1$ sites. Hence the
hypothesis of the theorem implies $w\#F\ge gt-o(t)$.
Take $C_k=0$ and use \eqref{eq:charge} with $m=0$, or just start
with the first active group. Then \eqref{eq:total} gives (i).
If along a subsequence $g\to0$, the trivial count already suffices,
so empty active sets cause no difficulty.

For $d>2$ put
\[
              C_k=\left(\frac{N_k}{L_{d-1}B}\right)^{1/(d-2)}.
\]
These are legitimate prefix savings up to $o(t)$. Here is the
uniformity argument. The bound for the size of a layer gives
$C_k\le t_k+o(t)$ uniformly, interpreting the error additively.
If $t_k=o(t)$, it suffices to use all $b^k$ prefixes. Otherwise
pass to a subsequence with $t_k/t$ bounded below. For $C_k\ge c>0$
use the induction hypothesis at height $t_k$, with the same $R,B$
and with parameter $\min(c/t_k,1)$. If $c>t_k$ and the class is
nonempty, then $c-t_k=o(t)$. A dyadic cell at height $t_k$ contains
a bounded number of possible $y_k$, since they have spacing $b^{-k}$
and $kw-t_k\in[0,w)$. This proves the required count
$2^{kw-c+o(t)}$. The argument works for every sequence of indices
and thresholds, hence uniformly. For $c\le0$ the claim is immediate.

Using $L_{d-1}=(d-1)wL_d$, we obtain
\[
    (d-1)w\sum_{k\in F} C_k^{d-2}
           =\frac{\sum_{k\in F}N_k}{L_d B}
           \ \ge\ (gt)^{d-1}-o(t^{d-1}).
\]
By \eqref{eq:charge}, $Y\ge gt-o(t)$.
The bound \eqref{eq:total}, together with $nw=t+O(1)$ and
$R=o(t)$, completes the induction.

\subsection{A band read from the most significant digit}

Partition the height axis into $[(k-1)B,kB)$,
$1\le k\le n=\lfloor t/B\rfloor$. Keep only complete groups inside
$[\ell,t)$. The missed end pieces account for $O(Bt^{d-1})=o(t^d)$
sites. Use base $b=2^B$, so $w=B$, and read ordinary prefixes.
For each length-$n$ word admitting an $x$ with the requisite hits,
choose one such witness. The costs below are uniform over those
choices. At the end one word meets at most $2^{B+1}$ cells at
height $t$.

Use the same activity fraction $1/R$, now with actual hit counts
$N_k$. Inactive groups cost $o(t^d)$. The scores
\[
                   C_k=\left(\frac{N_k}{L_d B}\right)^{1/(d-1)}
\]
give prefix savings by part (i) at height $kB$, including the same
small-height argument. The test for group $k$ now begins at digit
$k$, so take $J=\lfloor R/(2B)\rfloor$ and $\delta=J-1$.
The block ends at $k+J-1$.

Here a new feature is that two permitted words may use different
tails. Inside a parent of length $1/D$, $D=b^{k-1}$, a multiplier
$q\in[D,bD]$ maps the parent to an interval of length at most $b$
on the line. There are at most $b+1$ relevant integer translates
of each short open target. For one translate the preimage has
length at most $C2^{-R}/D$, less than one child of length
$1/(D b^J)$. Hence at most two children per translate are possible.
This gives $M\le 2(b+1)R\,2^{o(R)}$ and
$\log_2 M=o(JB)$. In particular we do not need to know any
digits past the tested block.

Since $w\#F\le t-\ell$, inequality \eqref{eq:charge} gives
\begin{equation}\label{eq:powerband}
   \frac1{V_d}\sum_{k\in F}N_k
   \le (Y+B)^d-(Y+B-t+\ell)_+^d .
\end{equation}
For fixed $u>0$ the function
$z\mapsto z^d-(z-u)_+^d$ is strictly increasing on $z\ge0$.
After division by $t^d$, compactness with $u=(t-\ell)/t$ bounded
below gives $Y\ge gt-o(t)$ from \eqref{eq:bandcount}.
Apply \eqref{eq:total} once more. This proves part (ii).

\subsection{Passage to a window of vanishing relative width}

Suppose $t-\ell\to\infty$, $t-\ell=o(t)$, and $B=o(t-\ell)$.
If a fraction at least $a-o(1)$ of the sites are hit, one complete
layer of width $B$ in the window has at least
\[
                  (a-o(1)) L_d B t^{d-1}
\]
hits. This follows by subdivision and \eqref{eq:slab}. There are
only $O(t)$ choices of that layer, and its upper height is
$t-o(t)$. Refining its cells to the final height costs $o(t)$ bits.
Part (i) therefore gives at most
\begin{equation}\label{eq:thin}
                  2^{(1-a^{1/(d-1)})t+o(t)}
\end{equation}
final cells. This step uses no regularity of the variation in
window widths.

\section{From weak convergence to a description}\label{sec:entropy}

\subsection{The small dictionary}

For a jointly invariant probability $\mu$, the Lebesgue decomposition
is invariant term by term. Each circle multiplication carries null
sets to null sets and preserves $m$. The absolutely continuous
part is a multiple of $m$, by the Riemann--Lebesgue lemma applied
to frequencies $k b_1^n$. Write $a=\sm(\mu)$ and, when $a>0$, write
\[
                      \mu=(1-a)m+a\nu,\qquad \nu\perp m.
\]

\begin{lemma}\label{lem:dictionary}
The entropy of the partition into $2^R$ equal half-open arcs
under $\nu$ is $o(R)$. There is a set of $2^{o(R)}$ such arcs
whose union has $\nu$-mass $1-o(1)$.
\end{lemma}

\begin{proof}
Use the joint ergodic decomposition of $\nu$ for the pair
$b_1,b_2$. Almost every component is carried by the same $m$-null
set of full $\nu$-measure. By Rudolph's theorem \cite{Rudolph}
almost every component has zero entropy for $b_1$.

For clarity, let $H_l$ denote the entropy of the first $l$ digits in
base $b_1$. For each fixed $l$ split the component space into
finitely many classes according to the distribution of these digits.
By continuity of entropy on this finite simplex, we can arrange that
the entropy of the mean vector in each class exceeds the mean of the
entropies by at most one bit. Let $\nu_i$ be the averaged components
and $p_i$ their class probabilities, omitting null classes. Each
$\nu_i$ is invariant under $b_1$. Thus
\[
       H_{kl}(\nu)\le H(p)+\sum_i p_i H_{kl}(\nu_i)
                       \le H(p)+k\sum_i p_i H_l(\nu_i).
\]
Divide by $kl$ and first let $k\to\infty$. The bound for the rate is
the component average of $H_l/l$ plus at most $1/l$. Letting
$l\to\infty$ gives zero by dominated convergence. Conversely,
mixing $\nu$ with $m$ changes the weighted sum of their block
entropies by at most one bit. Since the digit partition is generating,
this proves the entropy formula of Section~\ref{sec:intro} as well, repeating
the argument for each generator paired with any other one.

Choose $l=\lceil R/c_1\rceil$. Each base-$b_1$ cell meets at most
two dyadic cells at the required resolution. Hence the entropy of
the dyadic partition is $o(R)$. Choose $\epsilon_R\downarrow0$
so slowly that this entropy is $o(\epsilon_R R)$. Cells of mass
less than $2^{-\epsilon_R R}$ carry total mass $o(1)$, by summing
their information content. There are at most $2^{\epsilon_R R}$
other cells.
\end{proof}

\subsection{The order of the limits}

Suppose the uniform window laws converge to $\mu$ and $a>0$.
Enlarge the dyadic cells of Lemma~\ref{lem:dictionary} by one
cell length on either side and take open arcs. For each fixed $R$,
the lower limit of the hit fraction is at least $a-o_R(1)$ by
weak convergence. Let $R$ tend to infinity sufficiently slowly
along the given sequence so that this fraction is still at least
$a-o(1)$, $2^R=o(t)$ and, for thin windows,
$B=o(t-\ell)$. No rate of convergence of the laws is assumed.

In the annular case let $\ell/t\to\lambda<1$ and choose $s$ by
\eqref{eq:ann} with $a_{[\lambda,1]}(s)=a$. The number of hits
meets \eqref{eq:bandcount} with $g=1-s$ up to $o(t^d)$.
For thin windows take $s=1-a^{1/(d-1)}$.
In both cases there are at most $2^{st+o(t)}$ possible cells
by Section~\ref{sec:proofcounts}.

Here the passage from a cover to a description is effective. Record
the two endpoint ranks in the increasing list of integer products,
the integer hit threshold, the desired digit length and $R$. They
cost $O(\log(2+t))$ bits, since the number of sites is polynomial in
$t$. The enlarged arcs can be specified by a $2^R$-bit mask.
Sorting the products up to a given rank requires only integer
arithmetic, for instance by enumerating integers and testing
membership. Preimages of our arcs have rational endpoints. Testing
whether a fine dyadic cell contains a point with at least the stated
number of hits is a finite calculation with intervals, including
their endpoints. Count and list the cells in order and give the
index of the required one. We can use $\lfloor t\rfloor$ throughout
this enumeration by passing from the fine cells to their parents.
All overhead is $o(t)$. Thus $K_t(x)\le st+o(t)$.
If $a=0$ the trivial description suffices.

\subsection{One exceptional set for all upper tails}

It remains to prove Theorem~\ref{thm:upper} for $w$.
Along a subsequence realizing the upper limit of complexity, write
$s=\lim K_t(x)/t$. Pass to a further subsequence along which the
\emph{unweighted} joint law tends to $\pi$. Its position marginal
is $\omega$. All bounded monotone $w$ are continuous outside a
countable set of radii, so reweighting $\pi$ gives the prescribed
weighted limit.

For any $m$-null Borel set $Z$ on the circle, the result for annuli
gives, for all $u\in[0,1]$,
\begin{equation}\label{eq:dom}
       \pi\{r\ge u,\ y\in Z\}
           \le (1-s)^d-(u-s)_+^d.
\end{equation}
Indeed restrict the empirical laws to the corresponding closed
tail, whose boundary has zero position mass. Before normalization
the fraction of sites there tends to $1-u^d$. The case $u=1$
is immediate. The right side is the upper tail of the measure on
$[s,1]$ with density $d(r-s)^{d-1}$.
Integrate \eqref{eq:dom} against increasing step functions and then
approximate $w$, or use its superlevel sets. Dividing by the weight
integral proves \eqref{eq:point} on taking $Z$ to carry the entire
singular part of the weighted law. In particular no union of
exceptional sets over the weights is needed.

\section{Weyl sums with varying coefficients}\label{sec:phases}

A nonzero Fourier mode alone need not detect the full singular
part of a law. We first give a test using only this mode and short
strings of its subsequent values. Put $b=b_1$. For $h\ne0$ and
positive integers $R,M$, let
\[
 \mathcal L_{R,M}(\mu)=
 \max_{v^1,\ldots,v^M\in\overline{\mathbb D}^{\,R}}
 \int \max_{l\le M}
 \left|\frac1R\sum_{j=0}^{R-1} v^l_j e(h b^j y)\right|\dd\mu(y),
\]
where $\overline{\mathbb D}$ is the closed complex unit disk.
For fixed $R,M$ this is continuous in the weak topology by
compactness of the test family.

\begin{proposition}\label{prop:templates}
For every jointly invariant $\mu$,
\begin{align}
 \mathcal L_{R,M}(\mu)&\le
    \sm(\mu)+2\sqrt{\log(4M)/R},                         \label{eq:template}\\
 \sm(\mu)&=\lim_{\epsilon\downarrow0}\liminf_{R\to\infty}
                  \mathcal L_{R,\lceil\exp(\epsilon R)\rceil}(\mu).
                                                            \label{eq:detector}
\end{align}
Here $\log$ in the square root is natural. The inner lower limit
may be replaced by an upper limit.
\end{proposition}

\begin{proof}
For Haar measure remove the largest power of $b$ dividing $h$
by a change of variable. Conditional on $b^{j+1}y\bmod1$, the $b$
preimages for $b^j y$ are uniform. Thus the conditional mean of
$e(hb^j y)$ is zero. For the real part of any one summand, of either
sign, the conditional exponential moment at $t>0$ is at most
$\cosh t\le\exp(t^2/2)$, by convexity on $[-1,1]$. The same holds
for the imaginary part. Successive conditioning starting with
$j=0$ gives the bound $\exp(Rt^2/2)$ for each real sum.
The expected maximum of the $4M$ real sums is at most
$\log(4M)/t+Rt/2$ by the exponential bound and Jensen's inequality.
Use the factor $\sqrt2$ for passing to complex moduli and optimize
$t$. The singular part contributes at most its mass.

For the opposite inequality use the base-$b$ version of
Lemma~\ref{lem:dictionary} for $R+\lceil\sqrt R\rceil$ digits.
In each selected cell choose a representative $y_l$ and use the
vector with entries $e(-h b^j y_l)$. The corresponding absolute
average is at least $1-o(1)$ everywhere on the cell. Their number
is $\exp(o(R))$. This proves \eqref{eq:detector}.
\end{proof}

For any sequence of our empirical laws $\mu_n$, one also recovers
$A_w$ by replacing $\mathcal L(\mu)$ in \eqref{eq:detector} by
$\limsup_n\mathcal L(\mu_n)$. Indeed for each fixed pair $R,M$ this
is the maximum over cluster laws. The upper error is uniform and
for the lower bound we can test any one cluster law.
Taking a sequence of positive $\epsilon$ tending to zero also shows
that $A_w$ is Borel. For $A_{O,w}$ take the infimum, over positive
integers $l$, of the maximum integral of
$(1-l\dist_{\T}(y,O))_+$ over the cluster laws. This works by
compactness and monotonicity, and each maximum is a limsup of
continuous averages.

\begin{proposition}\label{prop:phases}
For any sequence of the indicated averages converging to $\mu$,
the upper limit of the moduli of the corresponding polynomially
twisted Weyl averages of fixed degree is at most $\sm(\mu)$,
uniformly over the coefficients.
\end{proposition}

\begin{proof}
Write $\rho_n$ for the normalized weights on exponent vectors,
extended by zero off their domains. Each fixed index translation
changes them by $o(1)$ in $\ell^1$. For the increasing weights this
follows by approximation by positive combinations of tails.
Replace a summand at $u$ by the mean of its translates
$u+j e_1$, $0\le j<R$, with $R$ fixed.
This changes the average by $o(1)$ independently of the phase.
The triangle inequality puts the resulting modulus below
the average of the absolute block sums.

For any $\epsilon>0$ all vectors $e(P(u+j e_1))$, $0\le j<R$,
can be approximated within $\epsilon$ in sup norm by a common
list of size $M=O_{D,\epsilon}((1+R)^{D(D+1)/2})$.
Indeed round the coefficients of the univariate polynomial in $j$
modulo one to a mesh of order $\epsilon R^{-l}$ in degree $l$.
The list is independent of $u$ and $P$. Thus after $n\to\infty$
the bound is $\epsilon+\mathcal L_{R,M}(\mu)$.
First let $R\to\infty$, then $\epsilon\downarrow0$.
\end{proof}

The proof applies whenever the corresponding lists for each fixed
accuracy have subexponential size in $R$. With the zero polynomial,
the profiles using $\delta_0$ give modulus $a_w(s)$ in
Theorem~\ref{thm:lower}, since $h$ is a nonzero integer. This proves
the stated twisted assertions once we have the lower construction.

\section{A translated cone and its complement}\label{sec:cone}

We construct the joint limits \eqref{eq:profile}. Fix one sampling
system, and choose the full simplex or one prescribed thin
window. Write $p=\omega$ or $\omega_1$, respectively. Fix an
ergodic law $\eta$ and a vector $v\ge0$ with
\[
                   0<\beta=r(v)<1.
\]
For a sampling height $t$ set
\[
 a_i=\lfloor t v_i/c_i\rfloor,\qquad
 Q=\prod_i b_i^{a_i},\qquad \log_2Q=\beta t+O(1).
\]
The constants in this section need only be uniform for the fixed
data. Denote the site set by $U_t$ and its cardinality by $N_t$.

\begin{lemma}[Shifted grids]\label{lem:grid}
There are offsets $y_t\in[0,1)$ such that for all but $o(Q)$ integers
$0\le j<Q$, the joint empirical law of each $x$ with
\[
       \dist_{\T}\left(x,\frac{j+y_t}{Q}\right)\le2^{-t}
\]
tends uniformly to $\Pi(p,v,\eta)$ as $t\to\infty$ along the
sampling system. Equivalently the maximum distance of the laws
from that profile over the retained intervals tends to zero in
any compatible weak metric.
\end{lemma}

\begin{proof}
Call $u$ inside when $u_i\ge a_i$ for all $i$. These sites have
limiting proportion $p(C(v))$, equal to $(1-\beta)^d$ or
$(1-\beta)^{d-1}$. At the grid centers they see
$b^{u-a} y_t$ modulo one, independently of $j$.
The translated inside sets are F{\o}lner. The mean ergodic theorem
gives a choice of $y_t$ for which the average there tends to $\eta$.
Indeed on $L^2(\eta)$ the commuting composition isometries $U_i$
have averages tending to zero on each difference $f-U_i f$ by
the boundary estimate. The orthogonal complement of the span of
these differences consists of common fixed vectors, since for
an isometry $U$, $U^*f=f$ implies $Uf=f$. These are constants by
ergodicity. Approximate finitely many tests in mean square and
increase their number slowly.

The normalized joint law inside must be the product of its
position marginal and $\eta$. In any joint limit, restricting to
any Borel set of positions produces an invariant submeasure on
the circle by joint invariance. It is a multiple of the ergodic
marginal. This proves the assertion for the inside part.

We give a direct argument for the outside part. This permits
positions of the cone with $\beta$ larger than the dimension one
is trying to attain. For any fixed $h\in\Z\setminus\{0\}$ and
weights $|z_u|\le1$, let $S$ be the outside sites. Orthogonality
on the grid gives
\begin{equation}\label{eq:orth}
 \frac1Q\sum_{j=0}^{Q-1}
  \left|\frac1{N_t}\sum_{u\in S} z_u
            e\left(h b^u\frac{j+y_t}{Q}\right)\right|^2
 \le\frac{\#\{u,u'\in S: Q\mid h(b^u-b^{u'})\}}{N_t^2}.
\end{equation}
For each $i$ let $r_i$ be the largest integer with $b_i^{r_i}\mid h$.
Except within $O_h(1)$ coordinate slices per coordinate, an outside
$u$ has $u_i+r_i<a_i$ for some $i$. For a collision we then have
$u'_i=u_i$. Otherwise, on removing the lower power of $b_i$ in the
difference, the remaining factor is coprime to $b_i$. This uses
pairwise coprimality and also works when $b_i$ is composite.
Every such slice contains $O(N_t/t)$ sites by \eqref{eq:slab}
and its fixed-coordinate bound. This proves that the right side
of \eqref{eq:orth} is $O_h(1/t)$.

Take continuous weights in the positions. Markov's inequality
followed by a diagonal choice leaves all but $o(Q)$ centers where
the outside limit is $p|_{\Delta\setminus C(v)}\otimes m$.
The zero mode follows from the position count. Finite linear
combinations of these product tests are uniformly dense.

For the passage to intervals discard a top strip of heights of
width tending to infinity but negligible compared with the window
width. This removes $o(N_t)$ sites. Elsewhere the displacement
after multiplication is bounded by two to the negative of that
strip width. Uniform continuity proves the claim.
\end{proof}

The offsets are allowed to change at every level. In particular,
the construction uses no periodic approximation to an invariant
law. For $\eta=\nuo$ an individual member of $O$ also suffices,
by the F{\o}lner property on a finite transitive system.

\section{A transfer argument at the critical dimension}\label{sec:transfer}

The grids already give the dimension and the local assertion,
independently of the quantitative Fourier criterion. We record
a version of the transfer step which also retains Fourier decay
without prescribing its rate. For background on mass transference
and large intersection properties see \cite{BV,He}.
For probabilities on the circle and $0\le s<1$ set
\[
 d_s(\nu,\nu')=
 \max\left\{\sup_{k\in\Z}|\widehat\nu(k)-\widehat{\nu'}(k)|,\
          \sup_I\frac{|\nu(I)-\nu'(I)|}{|I|^s}\right\},
\]
where $I$ ranges over arcs of positive length.

\begin{lemma}\label{lem:local}
Let $G_i$ be countably many open sets. For each $i$ assume there
are smooth probability densities $g_j$ with compact support in
$G_i$ converging weakly to $m$, with
$g_j(I)\le C_i |I|^s$ for all arcs $I$ and all $j$.
In every open interval there is a probability with compact support
in $\bigcap_i G_i$ which is Rajchman and satisfies
$\sigma(I)=o(|I|^s)$ uniformly. We can also arrange that along a
sequence of integers $n_l\to\infty$,
\begin{equation}\label{eq:gap}
       \sup_{|I|=2^{-n_l}}\sigma(I)\le 2^{-n_l(1-1/l)}.
\end{equation}
\end{lemma}

\begin{proof}
Start with a smooth probability density $f$ supported in a compact
subinterval. At step $i$ we may use smooth probabilities $g'_j$
supported in compact subsets of $G_i\cap\{f>0\}$, converging to
$f$ with a uniform $s$-power bound. Indeed multiply the given
densities by $f$, cut off smoothly inside $\{f>0\}$ losing $o(1)$
mass, and normalize. Here $f$ is the current density.

We can approximate $f$ arbitrarily closely in $d_s$ by a finite
convex combination of the $g'_j$. For each fixed $R$, the two
errors in the definition tend uniformly to zero on the tests
$|k|\le R$ and $|I|^{-1}\le R$. For the second, weak convergence
to an atomless measure gives uniform convergence on intervals,
by subdivision. After choosing one $g'_j$, the same two errors
tend to zero for $|k|$ and $|I|^{-1}$ large, respectively, by
smoothness and $s<1$. Given $\epsilon>0$, select successively
probabilities for which the errors are below $\epsilon/2$ outside
disjoint ranges of the test size. Within each range the errors
are bounded by a common constant, depending on $i,f$.
Averaging sufficiently many selected probabilities gives error
at most $\epsilon$ since each test is in at most one of the ranges.

Iterate with summable errors. The supports are nested and any
weak limit is Rajchman, since the Fourier coefficients converge
uniformly. For $s>0$ the uniform power bound gives an atomless
limit. For $s=0$ the uniform interval errors and bounded densities
at finite stages give this directly, by testing open arcs. We may
now pass to the limit on all intervals. Uniform convergence in the
second test norm gives the little $o$ bound by comparison with
a fixed smooth stage. To impose \eqref{eq:gap}, at stage $l$ take
$n_l$ large enough to have half the claimed bound, then choose the
sum of the remaining errors smaller than
$2^{-n_l(1-1/l-s)}/2$. We can increase the $n_l$ arbitrarily.
\end{proof}

\subsection{Application to the profiles}

For each system and sampling rule (full simplex or specified thin
window), take a countable dense set of vectors with $s<r(v)<1$
and a countable dense family in the space of jointly ergodic
probabilities. To require a particular profile as a limit, use
the countable open sets saying that beyond a given cutoff some
joint empirical law is within a prescribed positive tolerance of
the profile. All tests are continuous in the starting point.

For each fixed requirement, Lemma~\ref{lem:grid} supplies all
but $o(Q)$ of the grid centers. Put equal masses in smooth bumps
of radius $\rho=2^{-t}/2$ about those centers. These probabilities
tend weakly to $m$. Their masses on intervals of length $l$ are
bounded by
\begin{equation}\label{eq:bump}
           O\left(\min(1,l/\rho)(l+1/Q)\right)=O(l^s),
\end{equation}
since $1/Q\ll\rho^s$. Thus Lemma~\ref{lem:local} applies to
all the requirements. Continuity of \eqref{eq:profile} in $v$
and in $\eta$, and closedness of each joint cluster set, give
every required profile, including the endpoints. Passing to
weights is legitimate because their discontinuity sets have
zero position mass. This gives the first inclusion in
\eqref{eq:segments} on the support.

For the second inclusion we remove a null set. If $s>0$ the
probability gives zero mass to $\{\ubar<s\}$. By \eqref{eq:gap},
choosing $n_l$ sufficiently large, the events
$K_{n_l}(x)<n_l(1-2/l)$ have summable probabilities.
Hence $\obar=1$ almost everywhere. Theorem~\ref{thm:upper}
now gives the second inclusion and, using the profile for zero
on the full simplex, also $\ubar\le s$. These steps apply for
$s=0$ as well, with the lower bound automatic.

Restrict to a compact subset of positive measure where the assertions
hold and renormalize. The small ball bound persists. So does the
Rajchman property, since a density in $L^1(\sigma)$ can be
approximated there by trigonometric polynomials. Any such compact
subset has infinite $\HH^s$ measure for $s>0$, by the uniform
little $o$ bound. Every subset of positive outer measure requires
at least a constant times $2^{n_l(1-1/l)}$ intervals at scales
$2^{-n_l}$, so has upper box dimension one. The countable-cover
characterization of packing dimension gives packing dimension one.
This proves Theorem~\ref{thm:lower} and hence
Theorem~\ref{thm:first}. The endpoint $a=1$ has dimension zero
and admits nonatomic probabilities by the case $s=0$.

\section{When the series converges}\label{sec:conv}

Assume \eqref{eq:condensation} converges and
$\widehat\sigma(k)=O(\Psi(|k|))$. Fix $\epsilon>0$,
$h\ne0$ an integer, and a continuous test $f$ on $\Delta$
of modulus at most one, supported on $r\ge\epsilon$.
For real $t$ write
\[
 B_t(x)=\frac1{\#\{H<t\}}
          \sum_{H(u)<t} f(z_t(u)) e(hb^ux).
\]
For each multiplier $q\ge2^{\epsilon t}$, the number of other
multipliers in the sum at distance less than $2^{\epsilon t/2}$
from $q$ is $O(t^{d-1})$. After fixing the first $d-1$ exponents
there are at most a bounded number of choices left, since successive
values differ by a fixed factor. This gives
\begin{equation}\label{eq:l2}
          \int |B_t|^2\dd\sigma
            \ll_{h,\epsilon} 1/t+\Psi(2^{\epsilon t/2})
\end{equation}
by expansion, including the diagonal in the close pairs.

Subdivide each occupied dyadic interval into $J$ equal pieces and
take one sampling height from each nonempty piece. At fixed $J$
the right side of \eqref{eq:l2} is summable on the representatives
by Section~\ref{sec:criterion}. The averages tend to zero there
almost surely. Within each piece, the proportion of changed sites
is $O(1/J+1/t)$ and positions of the common sites change by
$O(1/J)$. Take all integer $J$ and use uniform continuity.
Then let $\epsilon$ decrease to zero, since the discarded bottom
has proportion at most $O(\epsilon^d)$ in the limit.
A countable dense set of continuous tests, all $h\ne0$, and the
position marginal now give the claimed joint convergence.
This proves Theorem~\ref{thm:sharp}(i).

\section{When the series diverges}\label{sec:div}

We construct a sequence of nonnegative trigonometric polynomials
of integral one, starting with $f=1$. At each step $f$ denotes the
current density and $D$ its degree. We will spread a single profile
requirement over a finite selection of levels. It is important to
retain sufficiently many levels when arranging frequency separation.

\subsection{One level}

As in Section~\ref{sec:transfer}, fix a system, a profile with
$s<\beta=r(v)<1$, a rule and an open tolerance around that profile.
Use the integers $Q$ and offsets $y_t$ of Lemma~\ref{lem:grid}.
Let $F_L$ be the Fej\'er kernel of integral one,
\[
                 F_L(y)=\frac1L\left|\sum_{k=0}^{L-1}e(ky)\right|^2.
\]
For a large constant $C$ fixed at this step, put
\begin{equation}\label{eq:fejer}
     L=\lceil C2^t/Q\rceil,\qquad
     W_t(x)=F_L(Qx-y_t),\qquad f_t(x)=f(x)W_t(x).
\end{equation}
When $Q>D$, $f_t$ has integral one and
\begin{equation}\label{eq:band}
 \widehat{f_t-f}(k)=0
          \quad\text{unless}\quad Q-D\le |k|\le LQ+D.
\end{equation}
Indeed all nonconstant modes of $W_t$ are at nonzero multiples
of $Q$. Its integral on every periodic cell of length $1/Q$ is
$1/Q$.

For a chosen tolerance the proportion of discarded centers in
Lemma~\ref{lem:grid} tends to zero. By the elementary bound
$F_L(y)\ll \min(L,(L\dist_{\T}(y,0)^2)^{-1})$ the mass of $W_t$
outside all intervals of radius $2^{-t}$ is $O(1/C)$.
The mass on the cells at discarded centers is $o(1)$.
Multiplying by $\|f\|_\infty$ bounds the loss for $f_t$.
Thus the probability of meeting the requirement can be made
arbitrarily close to one by choosing $C$ first and $t$ sufficiently
large afterwards.

We give a slightly strengthened interval estimate. Fix a positive
nondecreasing gauge $G(l)$ for $0<l\le1$ with
\[
                 \lim_{l\downarrow0}\frac{\log G(l)}{\log l}=s,
\]
for instance $G(l)=l^s$. We can impose the estimate for both $G$
and $l^s$ by replacing $G$ by their minimum.
Then
\begin{equation}\label{eq:intervalnorm}
             \sup_I\frac{|f_t(I)-f(I)|}{G(|I|)}\longrightarrow0 .
\end{equation}
Indeed $\sup_I|f_t(I)-f(I)|=O_f(1/Q)$ by integrating over complete
periods and at most two partial periods, using a derivative bound
for $f$. On $l=|I|\le1/Q$ we also have
\[
          f_t(I)\ll_{C,f} Q^{-1}\min(1,2^t l).
\]
Choose $s<s'<\beta$. On small intervals $G(l)\ge l^{s'}$.
Below $1/Q$ the additional estimate divided by $l^{s'}$ is
$O_{C,f}(2^{s't}/Q)$, and the contribution of $f(I)$ is
$O_f(Q^{s'-1})$. Above $1/Q$ use the uniform discrepancy estimate.
This proves \eqref{eq:intervalnorm}, even if $s=0$.

\subsection{Using an entire divergent tail}

Restrict first to the heights $T_j$ of the chosen system. By the
comparison after \eqref{eq:condensation},
$\sum_j\Psi(2^{2T_j})$ diverges. Split the list of occupied
indices into finitely many classes by their position on the list
modulo $p$. Choose $p$ so large that $2^{p-1}\beta>3$.
One class still has divergent sum. In that class the frequency
bands \eqref{eq:band} are disjoint after dropping a finite initial
part, since $\log_2(Q-D)=\beta t+O(1)$ and $LQ+D\le2^{2t}$.
We can require every band to start past any given frequency.

Given $\epsilon>0$, choose a finite selection in this class and
nonnegative weights $\alpha_t$ with
\[
         \sum_t\alpha_t=1,\qquad
               \alpha_t\le\epsilon\Psi(2^{2t}).
\]
It suffices to normalize a finite sum of the upper bounds exceeding
one. The new density $f'=\sum\alpha_t f_t$ has
\begin{equation}\label{eq:difference}
           |\widehat{f'-f}(k)|\le\epsilon\Psi(|k|),\qquad k\ne0.
\end{equation}
Only one term can change a given coefficient. In its band
$\widehat f(k)=0$ and $|\widehat f_t(k)|\le1$.
By \eqref{eq:intervalnorm} the interval error in the gauge norm
can independently be required to be smaller than any given
positive number. The open event of success at \emph{some} selected
level has probability as close to one as requested. The level that
works can depend on the point.

\subsection{Passing to a probability}

List the countably many requirements of
Section~\ref{sec:transfer} with the open tolerance and a lower
cutoff on the sampling index included. At step $l$ arrange that the union of
the open success events over the finite selection for the current
requirement has probability greater than $1-2^{-l-2}$. Choose a continuous function
between zero and one supported there with integral greater than
$1-2^{-l-1}$. By uniform trigonometric approximation, this integral
can be kept above $1-2^{-l}$ forever by taking all later bands
past a finite frequency. We always start the next bands above
the degree of the current polynomial. Thus a weak limit exists,
all coefficients stabilize, and \eqref{eq:difference} with
$\epsilon\to0$ gives little $o(\Psi)$. Borel--Cantelli gives
all but finitely many successes almost surely. For each profile
we included arbitrarily late indices with arbitrarily small
tolerances, so every prescribed limit occurs.

Use summable gauge errors, with future errors small enough for
\eqref{eq:gap}. The limit is atomless and has $\sigma(I)=o(G(|I|))$
by the fixed smooth stage comparison used in
Lemma~\ref{lem:local}. We can ensure full support as well. Every
nonzero nonnegative trigonometric polynomial has positive integral
on every open interval. At successive steps preserve a positive
integral against a bump in each member of a countable base by
the same trigonometric approximation. The arguments with
descriptions in Section~\ref{sec:transfer} give the assertions
about $\ubar,\obar$ and the inclusions. This proves
Theorem~\ref{thm:sharp}(ii).

\begin{remark}\label{rem:gauge}
The proof only approximates the boundary $r(v)=s$ by $r(v)>s$
when asking for infinitely many levels. This freedom gives the
gauge refinement in \eqref{eq:intervalnorm}. In particular every
specified gauge of logarithmic exponent $s$ tending to zero gives
infinite Hausdorff measure locally on the simultaneous exact set.
For the countable family of sequences in Theorem~\ref{thm:lower}
one can choose a common sufficiently slow $\Psi$ to obtain this
statement. In successive finite blocks of the positive integers
include at least one new occupied dyadic index for each of the first
$l$ systems at step $l$, and prescribe the value $1/l$ on the
corresponding block of double exponential frequencies. Extend
monotonically, including the endpoints at the indicated values.
\end{remark}

\section{Uniformity for thin windows under faster decay}\label{sec:four}

The convergent series proof used a grid of heights of fixed
relative spacing. This leaves an issue for windows whose relative
width tends to zero.

\begin{proposition}\label{prop:thin}
Suppose $\sigma$ is a probability such that for every $c>0$,
\[
          \sum_{n\ge1}\ \sup_{|k|\ge2^{cn}}|\widehat\sigma(k)|
                        <\infty .
\]
For $\sigma$-almost every $x$ the uniform circle averages in
\emph{all} windows $\ell\le H<t$ with $t-\ell\to\infty$ and
$0\le\ell<t$ converge to $m$. In particular the hypothesis holds
for $O((\log |k|)^{-1-\epsilon})$ decay with $\epsilon>0$.
\end{proposition}

\begin{proof}
Fix $h\ne0$ and a unit slab $n\le H<n+1$.
For large $n$ each multiplier in the slab has some coordinate
$c_i u_i\ge n/d$. Assign it to one such $i$. Within each resulting
set $S$ of distinct multipliers all are divisible by
$b_i^{\lfloor n/(dc_i)\rfloor}\ge 2^{n/(2d)}$.
Write $N=\#S$ and $M$ for the maximum number with a given first
exponent. Then $N=O(n^{d-1})$ and $M=O(n^{d-2})$.

In any relation $q_1+q_2=q_3+q_4$ in $S$ the minimum first
exponent occurs at least twice. Otherwise divide by the common
power of $b_1$ and reduce modulo $b_1$ to obtain a contradiction.
Choose the two positions and their multipliers in at most
$6NM$ ways, then choose a third multiplier freely.
The last is determined. This gives at most $6N^2M$ ordered
relations. In the fourth moment all other terms have frequencies
of absolute value at least $2^{n/(2d)}$. It follows that
\[
  \int \left|n^{1-d}\sum_{q\in S}e(hqx)\right|^4\dd\sigma(x)
        \ll n^{-d}+\sup_{|k|\ge 2^{n/(2d)}}|\widehat\sigma(k)|.
\]
Summing and taking all $h$ shows that each complete unit slab
contributes $o(n^{d-1})$ in every nonzero mode. The two partial
end slabs have $O((1+t)^{d-1})$ terms. The denominator for a
window of growing width is comparable to $(t-\ell)t^{d-1}$ by
the volume estimate. This proves the result, without restricting
how the endpoints may vary.
\end{proof}

Consequently the positive upper level sets considered here have
Fourier dimension zero, including in the thin case. Indeed a
probability with any power decay would give them zero mass.
This is consistent with the Rajchman conclusion at the critical
Hausdorff dimension. Proposition~\ref{prop:thin} is a sufficient
condition, and no sharp converse for general thin windows is claimed.
\clearpage
\phantomsection\addcontentsline{toc}{section}{References}
\par\medskip\noindent{\small\href{https://github.com/AxelHu/lean-formalizations/tree/046a300015f81fab80bb1286d989c0f4fc5ae1d5/empirical-spectrum}{Lean proofs and reproduction guide}\quad\textperiodcentered\quad\href{https://github.com/AxelHu/lean-formalizations/blob/046a300015f81fab80bb1286d989c0f4fc5ae1d5/empirical-spectrum/Routes.lean}{Formal statements}}\par

\end{document}